\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={An Elementary Proof That Every Nonnegative Real Number Is an L\texttwosuperior-Betti Number}}
\newtheorem{theorem}{Theorem}
\begin{document}
\title[Realizing arbitrary $L^2$-Betti numbers]{An Elementary Proof That Every Nonnegative Real Number Is an $L^2$-Betti Number}
\author{Luca Blanchi}
\date{December 24, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
We give an elementary proof of the algebraic realization theorem of Grabowski and of Pichot, Schick and \.{Z}uk. We realize every $x\in[0,1/8]$ as the von Neumann dimension of the kernel of a single fixed element of $\mathbb Z F_3$ by varying the quotient of $F_3$. All these quotients are central extensions of $(C_2\times C_2)\wr\mathbb Z$ by $C_2$. The proof reduces to a recurrence on finite intervals whose boundary conditions encode the binary digits of $8x$.
\end{abstract}
\maketitle

\section{The realization theorem}

Following Grabowski \cite{Grabowski}, we call $\dim_G\ker M$ an $L^2$-Betti number arising from $G$ if $M$ is a matrix over $\mathbb Q G$ acting by left convolution on copies of $\ell^2(G)$. Clearing denominators leaves the kernel unchanged. We take the trace of the kernel projection, summing diagonal traces with $\operatorname{tr}_G(E)=\langle E\delta_1,\delta_1\rangle$.

Austin \cite{Austin} obtained irrational values. Grabowski \cite[Theorem 1.3]{Grabowski} and, independently, Pichot, Schick and \.{Z}uk \cite[Theorem 11.1]{PSZ} realized every nonnegative real number over finitely generated groups. We deduce the algebraic part of their result from the following scalar case.

\begin{theorem}\label{main}
There is an element $T\in\mathbb Z F_3$ such that for every $x\in[0,1/8]$ the free group $F_3$ has a quotient $G$ fitting into a central extension
\[
 1\longrightarrow C_2\longrightarrow G\longrightarrow
 (C_2\times C_2)\wr\mathbb Z\longrightarrow 1
\]
for which the image $T_G$ satisfies $\dim_G\ker T_G=x$.
\end{theorem}

To realize $r\ge0$, take $x=(r-\lfloor r\rfloor)/8$. Eight copies of $T_G$ and a zero block of size $\lfloor r\rfloor$ give a block diagonal matrix of kernel dimension $r$. Each such $G$ requires three generators, since the lamp parities and shift modulo two give a quotient $C_2^3$.

Grabowski's scalar operator already admits a fixed expression, with the digits encoded in the action \cite[arXiv, Sections 5a and 6c, Lemma 6.4]{Grabowski}. The acting group can be amenable \cite[proof of Theorem 5.2]{GS}. Here one family of lamps cuts the line into intervals \cite[Section 3]{DS}. On an interval of length $m$, the commutator of two boundary involutions from the second family reads the $m$th digit of $8x$. Such intervals contribute $2^{-m}/8$ if the involutions commute and zero otherwise. For earlier uses of boundary conditions and local patterns see \cite[Section 4]{Austin} and \cite[Lemma 6.1 and Remarks 13.5--13.6]{PSZ}.

\section{The group and the operator}

Choose $b_m\in\{0,1\}$ with $8x=\sum_{m\ge1}b_m2^{-m}$, using all ones for $8x=1$. Set $d_1=1$ and $d_{m+1}=1-b_m$ for $m\ge1$. We use the central extensions of $C_2\wr\mathbb Z$ described by Fournier-Facio and Genevois \cite[Section 3]{FG}, in the coordinates of Bodart \cite[Proposition 1.1]{Bodart}.

Write $V=\bigoplus_{i\in\mathbb Z}\mathbb F_2 e_i$. Give $H=V\times\mathbb F_2$ the multiplication
\[
 (u,z)(v,w)=\left(u+v,z+w+\sum_{i<j}d_{j-i}u_i v_j\right).
\]
The sum is finite and bilinear, so multiplication is associative. The identity is $(0,0)$ and every square lies in the central subgroup generated by $c=(0,1)$. The involutions $a_i=(e_i,0)$ satisfy
\begin{equation}\label{commute}
 a_i a_j=c^{d_{j-i}}a_j a_i\qquad(i<j).
\end{equation}
The shift $e_i\mapsto e_{i+1}$ preserves the group law and fixes $c$.

Let $L=\bigoplus_{i\in\mathbb Z} C_2$ have generators $\ell_i$. Form $G=(L\times H)\rtimes\langle t\rangle$, where $t$ generates an infinite cyclic group acting by the shift on both families. Factoring out $\langle c\rangle$ gives $(C_2\times C_2)\wr\mathbb Z$. Since $d_1=1$, we have $c=[a_0,a_1]$, so $\ell=\ell_0$, $a=a_0$ and $t$ generate $G$.

In the free group on $\ell,a,t$ write $\ell_i=t^i\ell t^{-i}$, $a_i=t^iat^{-i}$ and $c=[a_0,a_1]$, with $[u,v]=uvu^{-1}v^{-1}$. In its rational group ring set
\[
 P_i=(1+\ell_i)/2,\qquad Q_i=1-P_i,\qquad B=\frac{1-c}{2}a_0 .
\]
Our element is $T=4A$, where
\begin{equation}\label{operator}
 A=P_0t-t^{-1}P_0-Q_{-1}B+Q_0a_2 .
\end{equation}
The factor four clears the denominators. From now on we use the same letters for the images in $\mathbb Q G$.

\section{The kernel on an interval}

On $\mathcal H=\ell^2(G)$ the $P_i,Q_i$ are commuting orthogonal projections. For $m\ge1$ put
\[
 p_m=Q_{-1}P_0\cdots P_{m-2}Q_{m-1},\qquad
 p_{m,r}=t^{-r}p_m t^r\quad(0\le r<m),
\]
with $p_1=Q_{-1}Q_0$. The two $Q$ factors mark consecutive cuts, one strictly to the left of zero and one at or to its right. Distinct choices prescribe opposite values at some site, so the $p_{m,r}$ are pairwise orthogonal. Each has trace $2^{-m-1}$ since the $m+1$ lamps are independent. As $\sum_{m\ge1}m2^{-m-1}=1$, their orthogonal sum is the identity. Indeed, the complementary projection annihilates $\delta_1$ and commutes with right translations.

Fix $m$ and write a vector in $\bigoplus_{r=0}^{m-1}p_{m,r}\mathcal H$ as $\sum_{r=0}^{m-1}t^{-r}u_r$ with $u_r\in p_m\mathcal H$. On a summand $t^{-r}u_r$ the first two terms of $A$ give
\[
 t^{1-r}P_{r-1}u_r-t^{-1-r}P_ru_r .
\]
The first term vanishes at $r=0$, the second at $r=m-1$. Otherwise the respective projections act as the identity. Both $B$ and $a_2$ commute with the lamp projections. The factors $Q_{-1}$ and $Q_0$ select the first and last components, respectively. On the last component conjugating $a_2$ by $t^{m-1}$ gives $a_{m+1}$.

Thus $A$ preserves the block. With the auxiliary values $u_{-1}=Bu_0$ and $u_m=a_{m+1}u_{m-1}$, the kernel equation becomes
\[
 u_{r+1}=u_{r-1}\qquad(0\le r<m).
\]
The even terms equal $u=u_0$ and the odd terms equal $Bu$. The right boundary condition reads $Bu=a_{m+1}u$ for odd $m$ and $u=a_{m+1}Bu$ for even $m$. Since $a_{m+1}^2=1$, both give the same equation, including for $m=1$ when the two boundary terms act on the same component.

Applying $(1+c)/2$ to $Bu=a_{m+1}u$ gives $a_{m+1}(1+c)u=0$, so $cu=-u$. Thus the boundary condition is equivalent to $cu=-u$ and $U_m u=u$, where $U_m=a_{m+1}a_0$. By \eqref{commute}, $U_m^2=c^{d_{m+1}}$. If $b_m=0$, this forces $u=0$ and we set $q_m=0$. If $b_m=1$, the projection onto the admissible initial values is
\[
 q_m=p_m\frac{(1-c)(1+U_m)}4 .
\]
Indeed $c$ and $U_m$ are commuting involutions. The elements $1,c,U_m,cU_m$ of $H$ are distinct since $c\ne1$ and $U_m$ maps to $e_{m+1}+e_0\ne0$ in $V$. As $p_m$ is supported in $L$, the coefficient of the identity gives $\operatorname{tr}_G(q_m)=2^{-m-1}/4$ in this case.

Finally, on $q_m\mathcal H$ we have $Bu=a_0u$. Hence
\[
 W_m=\frac1{\sqrt m}\sum_{r=0}^{m-1}t^{-r}a_0^r q_m
\]
maps $q_m\mathcal H$ onto the kernel in the $m$th block. Each $t^{-r}a_0^r q_m$ has initial projection $q_m$ and range in $p_{m,r}\mathcal H$. The ranges are orthogonal, so $W_m^*W_m=q_m$. The kernel projection is the orthogonal sum of the $W_mW_m^*$. By traciality,
\[
 \dim_G\ker T_G=\sum_{m\ge1}\operatorname{tr}_G(q_m)
 =\frac18\sum_{m\ge1}b_m2^{-m}=x .
\]
This proves Theorem~\ref{main}.

\end{document}